\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\eps}{\varepsilon}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\pos}{\operatorname{pos}}
\newcommand{\bnd}{\Lambda}

\title{Collision-Free Routing of Agents\\ That Vanish at Their Targets:\\ Makespan against the Largest Distance}
\hypersetup{pdftitle={Collision-Free Routing of Agents That Vanish at Their Targets: Makespan against the Largest Distance},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In an undirected graph, $k$ agents travel from their starts to their targets. In each step an agent stays or moves to a neighbour, no two agents share a vertex at the same time or an edge in the same step, each agent appears at its start at a time chosen by the schedule, and it vanishes when it reaches its target. Let $\lambda$ be the least possible makespan and $D$ the largest distance from a start to its target. The previous best bound is $\lambda\le 1+{}$the sum of the distances, and it was asked whether $\lambda\le 2D+k$ always holds. We show that it does not. For every $\eps>0$ there are a number $k$ and instances with $k$ agents and arbitrarily large $D$ such that $\lambda\ge(3-\eps)D$. Hence no bound $\lambda\le cD+g(k)$ with $c<3$ holds, for any function $g$. This remains true for graphs of maximum degree $3$ with pairwise distinct starts and targets. If the agents have shortest paths that split into $c$ classes such that any two paths of a class visit their common vertices in the same order, then $\lambda\le cD+k-1$. On path graphs this gives $\lambda\le2D+k-1$, which is attained for all $k\ge2$ and all $D\ge1$. If terminals and branching vertices can hold any number of agents, then $\lambda\le3D+2k(2k-1)$, and the constant $3$ is best possible in this relaxed model.
\end{abstract}

\section{Introduction}

Several agents share a network and must not collide. How much longer than the longest single trip does it take until the last agent has arrived? We study this question in the model of~\cite{src}. Time is discrete, and a vertex holds at most one agent at a time. Two agents never use the same edge in the same step. An agent enters the network at its start at a time that the schedule chooses, and it leaves the network when it reaches its target. Before it appears and after it has vanished it blocks nothing.

Let $k$ be the number of agents, $s_i$ and $t_i$ the start and the target of agent $i$, and
\[
D=\max_i\dist(s_i,t_i).
\]
Let $\lambda$ be the smallest makespan, that is, the smallest possible time of the last arrival. Clearly $\lambda\ge D$. It was shown in~\cite[Lemma~3]{src} that $\lambda\le1+\sum_i\dist(s_i,t_i)$ and that this is tight for two agents. The bound can be as large as $kD+1$. Two agents that travel in opposite directions along one long path need about $2D$ steps, and whether $\lambda\le2D+k$ holds for all instances was asked in~\cite[Section~7]{src}.

\paragraph{Results.}
To our knowledge, the following results are new. The first one answers this question in the negative and raises the necessary factor from $2$ to $3$.

\begin{theorem}\label{thm:main}
For every $\eps>0$ there are a number $k$ and an infinite family of instances with exactly $k$ agents, whose largest distances $D$ tend to infinity, such that $\lambda\ge(3-\eps)D$ for every instance of the family.
\end{theorem}

\begin{corollary}\label{cor:nobound}
For every $c<3$ and every function $g$ there is a number $k$ such that $\lambda\le cD+g(k)$ fails for infinitely many instances with $k$ agents.
\end{corollary}

\begin{proof}
Take $\eps>0$ with $3-\eps>c$ and fix the number $k$ of Theorem~\ref{thm:main}. Since $(3-\eps-c)D\to\infty$ along the family while $g(k)$ is fixed, $(3-\eps)D>cD+g(k)$ for all but finitely many of its instances.
\end{proof}

The second result says when a small factor does suffice.

\begin{theorem}\label{thm:classes}
Let the agents have shortest paths that split into $c$ classes such that any two paths of a class visit all their common vertices in the same order. Then $\lambda\le cD+k-1$. If the graph is a path, then $\lambda\le2D+k-1$. For all $k\ge2$ and $D\ge1$ there is an instance on a path graph with $k$ agents and largest distance $D$ for which $\lambda=2D+k-1$.
\end{theorem}

The third result shows that $3$ is the right constant if agents can wait where roads meet. Here a \emph{terminal} is a start or a target of some agent.

\begin{proposition}\label{prop:relaxed}
Suppose that every terminal and every vertex of degree at least $3$ can hold any number of agents at a time. Choose one shortest path per agent, let $U$ be the union of these paths, and call the terminals and the vertices of degree at least $3$ in $U$ the nodes of $U$. If no chosen path contains more than $m+1$ nodes, then
\[
\lambda\le3D+2km .
\]
The paths can be chosen such that $m\le2k-1$, so $\lambda\le3D+2k(2k-1)$.
\end{proposition}

The lower bound of Theorem~\ref{thm:main} holds in this relaxed model as well, and also for a restricted class of graphs in the original model.

\begin{proposition}\label{prop:variants}
Theorem~\ref{thm:main} remains true
\begin{enumerate}
\item[(a)] if all terminals and all vertices of degree at least $3$ can hold any number of agents at a time;
\item[(b)] in the original model, if the graphs are required to have maximum degree at most $3$ and all $2k$ starts and targets are required to be distinct.
\end{enumerate}
\end{proposition}

\begin{table}[ht]
\centering
\begin{tabular}{lll}
\toprule
Setting & Previous best bound & This paper\\
\midrule
all graphs, upper bound & $1+\sum_i\dist(s_i,t_i)$ \,\cite{src} & \\
all graphs, necessary factor of $D$ & $2$, from two agents \,\cite{src} & $3$\\
$c$ consistently ordered classes & $1+\sum_i\dist(s_i,t_i)$ \,\cite{src} & $cD+k-1$\\
path graphs & $1+\sum_i\dist(s_i,t_i)$ \,\cite{src} & $2D+k-1$, tight\\
room at terminals and branchings & $1+\sum_i\dist(s_i,t_i)$ \,\cite{src} & $3D+2k(2k-1)$\\
\bottomrule
\end{tabular}
\caption{Bounds on the makespan $\lambda$ for $k$ agents with largest distance $D$. The entry $2$ in the second row is implied by the tightness for two agents in~\cite{src}.}
\label{tab:bounds}
\end{table}

\paragraph{Idea of the lower bound.}
A long road without passing places is used in one direction at a time. If agents wait at both ends, one side has to let the other pass first. We combine roads of several lengths such that some agents reach the next road just after the slot for their direction has closed. They lose the time of two further crossings. Detours are excluded by a graph without short cycles, and the planner cannot protect particular vertices because every large set of vertices contains both ends of a road of every length. The resulting guarantee improves step by step: if agents can be made late at a ratio $r$ of time to distance, then they can also be made late at every ratio below $4r/(r+1)$. Starting from $1$ this gives $2,\ 8/3,\ 32/11,\dots$ with limit $3$. Section~\ref{sec:example} shows the first two levels on a single road.

\paragraph{Scope.}
Theorem~\ref{thm:main} is an existence result. The graph comes from the probabilistic method and $k$ is very large. We do not give an explicit instance with $\lambda>2D+k$, and we do not determine the smallest $k$ for which one exists. We do not know whether a bound $\lambda\le cD+g(k)$ with a constant $c$ holds for all graphs in the original model; Proposition~\ref{prop:relaxed} needs places to wait.

\section{Model}\label{sec:model}

Let $G$ be a connected undirected simple graph. Agent $i\in\{1,\dots,k\}$ has a start $s_i$ and a target $t_i\ne s_i$. A schedule chooses for each agent a time $x_i\in\{0,1,2,\dots\}$ at which it appears at $s_i$. In the step from time $\tau$ to $\tau+1$ an agent that is present stays at its vertex or moves to a neighbour. When it reaches $t_i$ for the first time, it occupies $t_i$ at that time and is absent at all later times. At any time no two present agents are at the same vertex, and in any step no two agents use the same edge, in whatever directions. The makespan is the time of the last arrival, and $\lambda$ is the minimum over all schedules. A schedule exists, since the agents can travel one after another.

Different agents may have the same start or the same target. Proposition~\ref{prop:variants}(b) shows that Theorem~\ref{thm:main} does not depend on this.

\section{The first two levels on one road}\label{sec:example}

This section is an illustration and is not used in the proofs. Consider one road of length $1$ between $v$ and $w$, without passing places. Time is measured in the same unit, and we ignore single steps. Two agents that cross the road in opposite directions are never on it at the same time, since they would have to pass each other. So the time intervals of their crossings are disjoint.

\paragraph{Level one: ratio 2.}
Let one agent at $v$ want to go to $w$ and one agent at $w$ want to go to $v$, both ready at time $0$. The crossings are disjoint and each takes time at least $1$. So the later agent arrives at time at least $2$, after a trip of length $1$. This is the ratio $2$. If everybody is ready at time $0$, a single road gives no more: the planner sends all agents at $v$ first and all agents at $w$ right after them, and nobody arrives much later than at time $2$.

\paragraph{Level two: ratio $8/3$.}
Suppose now that level one has been used on shorter roads before. Then agents can be made late at the ratio $2$: for every $x\in[0,1]$ there are agents at $v$ and agents at $w$ that are ready only at time $x$ and have travelled the distance $x/2$. Let the first crossing go from $v$ to $w$, and let $s$ be the last time at which an agent enters at $v$ before the first agent enters at $w$. That agent enters at $w$ no earlier than at time $s+1$, and it reaches $v$ no earlier than at time $s+2$.
\begin{itemize}
\item If $s\ge1$, the agents at $w$ that were ready at time $0$ reach $v$ at time $s+2\ge3$ or later. Their distance is $1$, so the ratio is at least $3$.
\item If $s<1$, consider the agents at $v$ that are ready just after time $s$. They have missed the slot. They wait for the opposite crossing, enter at time $s+2$ or later and arrive at time $s+3$ or later. Their distance is $s/2+1$, so the ratio is at least
\[
\frac{s+3}{s/2+1}=2+\frac{2}{s+2}\ \ge\ \frac83 ,
\]
and it comes close to $8/3$ only if $s$ is close to $1$.
\end{itemize}
So some agent is late at the ratio $8/3$, up to an error that comes from the phrase ``just after''. With finitely many degrees of lateness $x_i=i/q$, $i=0,\dots,q$, an agent of degree $i$ is only guaranteed to arrive at time $x_i+3-1/q$ (Lemma~\ref{lem:edge} below). For $q=2$ the three cases are as follows.
\begin{center}
\begin{tabular}{lccc}
\toprule
ready at time $x_i$ & $0$ & $1/2$ & $1$\\
distance $1+x_i/2$ & $1$ & $5/4$ & $3/2$\\
guaranteed arrival $x_i+5/2$ & $5/2$ & $3$ & $7/2$\\
ratio & $5/2$ & $12/5$ & $7/3$\\
\bottomrule
\end{tabular}
\end{center}
The planner decides which column occurs, so $q=2$ guarantees the ratio $7/3$. For general $q$ the last column gives $(4-1/q)/(3/2)$, which tends to $8/3$. With the ratio $r$ in place of $2$ the last column has the distance $1+1/r$ and the limit is $4/(1+1/r)=4r/(r+1)$.

Which vertex becomes late, and by how much, is the planner's choice. The proof therefore works with a graph in which almost every vertex can be made late, and it treats the possible outcomes separately.

\section{The instances}\label{sec:instances}

\subsection{A graph with many classes of edges}

\begin{lemma}\label{lem:graph}
For all integers $C\ge1$, $g\ge3$ and every $\alpha>0$ there is a graph $H=(V,E_1\cup\dots\cup E_C)$ with $n\ge1$ vertices and pairwise disjoint sets $E_1,\dots,E_C$ such that $H$ has no cycle with at most $g$ edges, and for every $c$ every independent set of $(V,E_c)$ has at most $\alpha n$ vertices.
\end{lemma}

\begin{proof}
Let $0<\theta<1/g$ and take $N$ vertices. Let $p=N^{\theta-1}$, where $N$ is so large that $Cp\le1$. Independently for each pair of vertices, the pair becomes an edge of class $c$ with probability $p$ for each $c=1,\dots,C$, and no edge with probability $1-Cp$. There are at most $N^i$ possible cycles with $i$ edges, and each is present with probability $(Cp)^i$. So the expected number of cycles with at most $g$ edges is at most
\[
\sum_{i=3}^{g}(CpN)^i=\sum_{i=3}^g(CN^\theta)^i\le g\,C^gN^{\theta g}=o(N).
\]
By Markov's inequality, with probability $1-o(1)$ there are at most $N/2$ such cycles.

Let $a=\lceil\alpha N/2\rceil$. The expected number of pairs of a class $c$ and a set of $a$ vertices that is independent in class $c$ is at most
\[
C\binom Na(1-p)^{a(a-1)/2}\le C\exp\Big(a\Big(\ln N-\frac{p(a-1)}2\Big)\Big),
\]
which tends to $0$, because $p(a-1)$ has order $N^\theta$. So for large $N$ there is an outcome with at most $N/2$ cycles of at most $g$ edges and with no independent set of size $a$ in any class.

Delete one vertex of each of these cycles. This leaves $n\ge N/2$ vertices and no cycle with at most $g$ edges. A set of more than $\alpha n\ge\alpha N/2$ remaining vertices has at least $a$ elements. If it were independent in some class, it would contain an independent set of size $a$ of the original graph, which does not exist.
\end{proof}

One graph $H$ serves all $C$ classes at once, and the bound on independent sets holds in every single class.

\subsection{Construction}\label{sec:construction}

The data of an instance are an integer $C\ge1$, positive rational lengths $l_1,\dots,l_C$, a rational number $\bnd\ge l_1$, a number $\alpha\in(0,1)$, and a positive integer $M$ such that all $Ml_c$ and $M\bnd$ are integers. Let $l_{\min}=\min_cl_c$ and let
\[
g\ge\max\Big\{3,\ C+\frac{3\bnd}{l_{\min}}\Big\}
\]
be an integer. Let $H$ be a graph from Lemma~\ref{lem:graph} for $C,g,\alpha$. It does not depend on $M$.

Replace each edge of class $E_c$ by a path with $Ml_c$ edges. If the result is not connected, join its components in a tree-like way by paths with $3M\bnd+1$ edges whose ends are vertices of $H$. This creates no new cycle. We call these paths \emph{joining paths}, and we call the resulting connected graph $G_M$. The vertices of $H$ are called \emph{skeleton vertices} and the edges of $H$ \emph{skeleton edges}. We use the same name for a skeleton edge and for the path that replaces it. All inner vertices of the paths that replace edges, and of joining paths, have degree $2$ in $G_M$.

\emph{From now on all lengths and times in $G_M$ are divided by $M$.} A skeleton edge of class $c$ has length $l_c$, one step takes the time $1/M$, and an agent moves with speed at most $1$.

An \emph{increasing path} is a walk in $H$ whose edges lie in classes with strictly increasing indices. A single vertex is a trivial increasing path. An increasing path has at most $C$ edges and never repeats an edge. It is a path: otherwise consider a repeated vertex such that the walk between the two visits has no other repetition. This part is a closed walk with distinct edges, so it has at least three edges and is a cycle with at most $C\le g$ edges, which $H$ does not have. Write $|P|$ for the length of $P$. An increasing path has a direction. If $P$ ends at $v$ and $vw$ is an edge whose class index is larger than all indices on $P$, then $P+vw$ denotes the extended increasing path.

\emph{Agents.} For each increasing path $P$ with $0<|P|\le\bnd$ there is one agent, which has to travel from the first to the last vertex of $P$. We say that the agent \emph{has the path} $P$. The set of these paths depends on $H$, the lengths $l_c$ and $\bnd$, but not on $M$. So the number $k$ of agents does not depend on $M$.

\subsection{Uniqueness, crossings, exclusion}

\begin{lemma}[Uniqueness]\label{lem:unique}
Let $P$ be an increasing path from $u$ to $v$ and let $e$ be a skeleton edge on $P$. Every walk from $u$ to $v$ in $G_M$ that does not use all unit edges of $e$ has length greater than $3\bnd$. In particular, if $0<|P|\le\bnd$, then $P$ is the unique shortest path from $u$ to $v$ and $\dist(u,v)=|P|$.
\end{lemma}

\begin{proof}
The walk contains a path $R$ from $u$ to $v$ that uses only edges of the walk. Since $R$ misses a unit edge of $e$, it differs from $P$. The ends of $R$ are skeleton vertices and the inner vertices of skeleton edges and joining paths have degree $2$. So $R$ is composed of entire skeleton edges and entire joining paths. If it contains a joining path, its length is greater than $3\bnd$. Otherwise $R$ is a path in $H$. Two different paths with the same ends contain a cycle in their union, which has more than $g$ edges. As $P$ has at most $C$ edges, $R$ has more than $g-C$ edges, and its length is greater than $(g-C)l_{\min}\ge3\bnd$.
\end{proof}

So the distances of all agents are at most $\bnd$, and the agent with path $P$ has distance $|P|$.

\medskip
\emph{In the rest of this section and in Section~\ref{sec:late} we fix a schedule with makespan $T\le3\bnd$.} For a schedule with $T>3\bnd$ there will be nothing to prove.

\begin{lemma}[Crossings]\label{lem:cross}
Let an agent have the path $v_0,v_1,\dots,v_m$ and let $e_i=v_{i-1}v_i$. Then it visits every $v_i$. Let $a_i$ be the time of its first visit to $v_i$. For every $i\ge1$ there is a time $b_i\ge a_{i-1}$ with the following property. The agent is at $v_{i-1}$ at time $b_i$, at $v_i$ at time $a_i$, and strictly inside $e_i$ at all times between. In particular $a_i\ge b_i+|e_i|\ge a_{i-1}+|e_i|$.
\end{lemma}

We say that the agent \emph{crosses} $e_i$ from $v_{i-1}$ to $v_i$ during $[b_i,a_i]$. Its crossing \emph{starts} at $b_i$.

\begin{proof}
The agent is present from its appearance to its arrival, during a time of at most $T\le3\bnd$, so its route is a walk from $v_0$ to $v_m$ of length at most $3\bnd$. By Lemma~\ref{lem:unique} it uses all unit edges of all $e_i$ and hence visits all $v_i$. The time $a_0$ is the time of its appearance.

Let $i\ge1$. The part of the route up to time $a_i$ is a walk from $v_0$ to $v_i$ of length at most $3\bnd$. By Lemma~\ref{lem:unique}, applied to the increasing path $v_0,\dots,v_i$, this part uses all unit edges of $e_i$, among them the unit edge at $v_i$. It is at $v_i$ only at its end. So its last step is a move along this unit edge into $v_i$.

Let $b_i<a_i$ be the last time before $a_i$ at which the agent is at a skeleton vertex. It exists, since $v_0$ is a skeleton vertex. At all times strictly between $b_i$ and $a_i$ the agent is at inner vertices of one and the same skeleton edge or joining path, and by the last step this is $e_i$. (If there is no time strictly between, the last step leads from $b_i$ to $a_i$ along $e_i$, which then consists of one unit edge.) So the vertex at time $b_i$ is an end of $e_i$. It is not $v_i$, because $a_i$ is the first visit there. Hence it is $v_{i-1}$, and $b_i\ge a_{i-1}$. Moving from one end of $e_i$ to the other takes at least the time $|e_i|$.
\end{proof}

Waiting, turning back, side trips and late appearances are allowed here. They all lie before $b_i$ or inside the interval $[b_i,a_i]$, and only first visits are used.

\begin{lemma}[Exclusion]\label{lem:excl}
Let one agent cross $e=vw$ from $v$ to $w$ during $[b,a]$ and another agent cross $e$ from $w$ to $v$ during $[b',a']$. Then the closed intervals $[b,a]$ and $[b',a']$ are disjoint. If the ends $v,w$ can hold any number of agents, the intervals have at most one point in common.
\end{lemma}

\begin{proof}
Suppose that the intervals meet, and let $I=[\max(b,b'),\min(a,a')]$. Its ends are times of the schedule. During $I$ both agents are present and on $e$. Let $\pi(\tau),\pi'(\tau)\in\{0,1,\dots,M|e|\}$ be their positions, counted in unit edges from $v$. At the beginning of $I$ we have $\pi\le\pi'$, since $\pi=0$ at time $b$ and $\pi'=M|e|$ at time $b'$. At the end of $I$ we have $\pi\ge\pi'$, since $\pi=M|e|$ at time $a$ and $\pi'=0$ at time $a'$. In each step $\pi-\pi'$ is an integer and changes by at most $2$. So either $\pi=\pi'$ at some time in $I$, or $\pi-\pi'$ jumps from $-1$ to $1$ in one step. In the first case the agents share a vertex. In the second case they move from $j$ to $j+1$ and from $j+1$ to $j$ and share an edge. Neither is allowed, so the intervals are disjoint.

Now let the ends of $e$ hold any number of agents, and suppose that $I$ has more than one point. At the beginning of $I$ one agent is at its starting end, at time $b$ or $b'$. If the other were at the same end, that end would be its goal, and its crossing, and with it $I$, would end at this time. So $\pi<\pi'$ at the beginning of $I$, and in the same way $\pi>\pi'$ at its end. At the times strictly inside $I$ both agents are at inner vertices of $e$, where they cannot meet. So the jump from $-1$ to $1$ occurs, which is not allowed either.
\end{proof}

\section{Late vertices}\label{sec:late}

We keep the schedule with $T\le3\bnd$. For an increasing path $P$ let $f(P)$ be the minimum, over all agents whose path begins with $P$, of the time of the first visit to the last vertex of $P$. If there is no such agent, $f(P)=\infty$. Since an agent whose path begins with $P+vw$ also has a path that begins with $P$, Lemma~\ref{lem:cross} gives
\begin{equation}\label{eq:extend}
f(P+vw)\ge f(P)+|vw| .
\end{equation}

\begin{definition}
Let $t,b\ge0$ be real and $c\ge0$ an integer. A vertex $v\in V$ is \emph{$(t,b,c)$-late} if there is an increasing path $P$ that ends at $v$, uses only classes with index at most $c$, and satisfies $|P|\le b$ and $f(P)\ge t$.
\end{definition}

The property is preserved if $t$ decreases or if $b$ or $c$ increases. Every vertex is $(0,0,0)$-late because of its trivial path. The next statement says that lateness can be produced at the ratio $r$ of time to distance.

\begin{definition}[Statement $S(r)$, for real $r\ge1$]\label{def:S}
For all $z,d,\theta>0$ there are an integer $C'\ge1$, positive rational numbers $\ell_1,\dots,\ell_{C'}$ and a number $\alpha'>0$ such that the following holds.

\emph{For} every instance of Section~\ref{sec:construction} and every index $c\ge0$ such that the classes $c+1,\dots,c+C'$ exist, have the lengths $\ell_1,\dots,\ell_{C'}$ in this order, and have no independent set with more than $\alpha'n$ vertices; for every schedule with $T\le3\bnd$; for all $t,b\ge0$; and for every set $X$ of $(t,b,c)$-late vertices: all but at most $\theta n$ vertices of $X$ are
\[
\Big(t+z,\ b+\frac zr+d,\ c+C'\Big)\text{-late}.
\]
\end{definition}

The list $\ell_1,\dots,\ell_{C'}$ and $\alpha'$ depend on $r,z,d,\theta$ only. They are fixed before the graph, the other classes, $\bnd$, $M$, the schedule, $t$, $b$, $c$ and $X$. The number of exceptions is compared with $n$ and not with $|X|$. If $1\le r'\le r$, then $S(r)$ implies $S(r')$.

\begin{lemma}\label{lem:S1}
$S(1)$ holds.
\end{lemma}

\begin{proof}
Given $z,d,\theta$, take $C'=1$, a rational number $\ell_1\in[z,z+d]$ and $\alpha'=\theta$. The vertices of $X$ that have no neighbour in $X$ in class $c+1$ form an independent set of this class, so there are at most $\theta n$ of them. Every other $w\in X$ has a neighbour $v\in X$ in class $c+1$. Let $P$ be an increasing path that shows that $v$ is $(t,b,c)$-late. Then $P+vw$ is an increasing path with $f(P+vw)\ge t+\ell_1\ge t+z$ by~\eqref{eq:extend} and $|P+vw|\le b+\ell_1\le b+z+d$.
\end{proof}

The next lemma contains the gain on one long edge.

\begin{lemma}[One long edge]\label{lem:edge}
Let $h>0$, let $q\ge1$ be an integer and $x_i=ih/q$ for $i=0,\dots,q$. Let $e=vw$ be a skeleton edge of length $h$ in class $c'$, and let $t\ge0$. For $i=0,\dots,q$ let $P_i$ be an increasing path that ends at $v$ and $Q_i$ an increasing path that ends at $w$. Let all these paths use only classes with index less than $c'$, and let $f(P_i)\ge t+x_i$ and $f(Q_i)\ge t+x_i$. Then there is an $i$ such that
\[
\max\{f(P_i+vw),\,f(Q_i+wv)\}\ \ge\ t+x_i+3h-\frac hq .
\]
\end{lemma}

\begin{proof}
Let $A_i$ be the set of agents whose path begins with $P_i+vw$ and $B_i$ the set of agents whose path begins with $Q_i+wv$. If $A_0$ or $B_0$ is empty, then $f(P_0+vw)=\infty$ or $f(Q_0+wv)=\infty$, and $i=0$ has the required property. So let $A_0$ and $B_0$ be non-empty, and let $A=\bigcup_iA_i$ and $B=\bigcup_iB_i$. No agent is in both sets, because its path uses $e$ only once.

By Lemma~\ref{lem:cross}, every agent of $A_i$ crosses $e$ from $v$ to $w$, and its crossing starts at or after its first visit to $v$, hence at or after $t+x_i$. The corresponding statement holds for $B_i$. By Lemma~\ref{lem:excl}, the crossing of an agent of $A$ and the crossing of an agent of $B$ have at most one point in common. (In the original model they have none, but this weaker property suffices.) Since each crossing takes at least the time $h>0$, two such crossings do not start at the same time, and the one that starts later starts no earlier than the other one ends.

The earliest start in $A$ therefore differs from the earliest start in $B$. By symmetry we may assume that the one in $A$ is earlier. Let $s_B$ be the earliest start in $B$, and let $s$ be the latest start in $A$ before $s_B$. Then $s\ge t$ and $s_B\ge s+h$.

\emph{Case $s\ge t+h$.} Every agent of $B_0$ starts its crossing at $s_B$ or later and reaches $v$ no earlier than at time $s_B+h\ge s+2h\ge t+3h$. So $f(Q_0+wv)\ge t+3h$, and $i=0$ has the required property.

\emph{Case $s<t+h$.} Let $i$ be minimal with $t+x_i>s$. It exists, since $t+x_q=t+h>s$, and $i\ge1$, since $t+x_0=t\le s$. By minimality $t+x_{i-1}\le s$, that is,
\[
x_i\le s-t+\frac hq .
\]
If $A_i$ is empty, $f(P_i+vw)=\infty$. Otherwise every agent of $A_i$ starts its crossing at or after $t+x_i>s$. By the choice of $s$ it does not start before $s_B$. So it starts after the crossing of an agent of $B$ that starts at $s_B$, and hence no earlier than this crossing ends, which is at time $s_B+h\ge s+2h$ or later. It reaches $w$ no earlier than at time
\[
s+3h\ \ge\ t+x_i-\frac hq+3h .
\]
So $f(P_i+vw)\ge t+x_i+3h-h/q$.
\end{proof}

\begin{lemma}[Improvement]\label{lem:improve}
Let $1\le r<3$. If $S(r)$ holds, then $S(r')$ holds for every $r'$ with $1\le r'<4r/(r+1)$.
\end{lemma}

\begin{proof}
Let $z,d,\theta>0$ be given. We first fix all constants.

\emph{Constants.} For $h>0$ and $0\le x\le h$ the quotient $(x+3h)/(x/r+h)$ is non-increasing in $x$, because the numerator of its derivative is $(x/r+h)-(x+3h)/r=h(1-3/r)<0$. At $x=h$ it is $4r/(r+1)$. Hence
\begin{equation}\label{eq:quot}
\frac xr+h\le\frac{r+1}{4r}\,(x+3h)\qquad(0\le x\le h).
\end{equation}
Let
\[
\eta=\frac1{r'}-\frac{r+1}{4r}>0,\qquad q=\Big\lceil\frac1\eta\Big\rceil,
\]
let $h$ be a rational number with $0<h\le d/4$, and let
\[
d'=\eta h,\qquad x_i=\frac{ih}q,\qquad g_i=x_i+3h-\frac hq\qquad(i=0,\dots,q).
\]
Then $2h\le g_i\le4h$, and by~\eqref{eq:quot}, $r'\ge1$ and $x_i+3h\ge3h$,
\begin{equation}\label{eq:ratio}
\frac{x_i}r+d'+h\ \le\ \frac{x_i+3h}{r'}-\eta(x_i+3h)+\eta h\ \le\ \frac{x_i+3h}{r'}-2\eta h\ \le\ \frac{g_i}{r'},
\end{equation}
where the last step uses $h/(qr')\le\eta h$. Let
\[
K=\Big\lceil\frac z{2h}\Big\rceil,\qquad \theta_0=\frac\theta{K(q+1)^K}.
\]
For $i=1,\dots,q$ let $L_i$ be the list of lengths and $\alpha_i$ the number that $S(r)$ provides for $x_i,d',\theta_0$ in place of $z,d,\theta$. Let $L$ be the concatenation of $L_1,\dots,L_q$ and the single length $h$. Let $\alpha'=\min\{\theta_0,\alpha_1,\dots,\alpha_q\}$.

\emph{Macro-step.} Let $X$ be a set of $(t,b,c)$-late vertices, let the classes after $c$ have the lengths in $L$, let $c'$ be the last of them, and let none of them have an independent set with more than $\alpha'n$ vertices. For $i=1,\dots,q$ we apply $S(r)$ to the block of classes with the lengths $L_i$, each time to the same set $X$. This is possible, since the vertices of $X$ are also $(t,b,c'')$-late for every $c''\ge c$. We remove the exceptions, which are at most $q\theta_0n$ vertices in total, and call the remaining set $X'$. For every $v\in X'$ and every $i\in\{0,\dots,q\}$ there is an increasing path $P_i^v$ that ends at $v$, uses only classes with index less than $c'$, and satisfies
\[
f(P_i^v)\ge t+x_i,\qquad |P_i^v|\le b+\frac{x_i}r+d' .
\]
For $i=0$ this is a path that shows that $v$ is $(t,b,c)$-late.

Let $vw$ be an edge of class $c'$ with $v,w\in X'$. By Lemma~\ref{lem:edge}, applied to $P_i=P_i^v$ and $Q_i=P_i^w$, and by~\eqref{eq:ratio}, there are an $i$ and an end $y$ of this edge such that $y$ is $(t+g_i,\,b+g_i/r',\,c')$-late. Indeed, if $f(P_i^v+vw)\ge t+g_i$, then $y=w$ and the length of $P_i^v+vw$ is at most $b+x_i/r+d'+h\le b+g_i/r'$. In the other case $y=v$. So no edge of class $c'$ joins two vertices of $X'$ that do not have the property for any $i$. These vertices form an independent set of class $c'$, and there are at most $\theta_0n$ of them. In summary:
\begin{quote}
For all but at most $(q+1)\theta_0n$ vertices $y\in X$ there is an outcome $i\in\{0,\dots,q\}$ such that $y$ is $(t+g_i,\,b+g_i/r',\,c')$-late.
\end{quote}

\emph{Iteration.} Consider the sequences $\sigma=(i_1,\dots,i_j)$ with $0\le j<K$ and entries in $\{0,\dots,q\}$, ordered by their length $j$ and arbitrarily within one length. There are at most $K(q+1)^{K-1}$ of them. The required list $\ell_1,\dots,\ell_{C'}$ consists of one copy of $L$ for each $\sigma$, in this order. This list and $\alpha'$ depend on $r,r',z,d,\theta$ only. It remains to show that they have the property in Definition~\ref{def:S}.

Let $X$ be a set of $(t,b,c)$-late vertices. Put $X_{()}=X$. We process the sequences in the given order. Write $G_\sigma=g_{i_1}+\dots+g_{i_j}$. When $\sigma$ is processed, all vertices of $X_\sigma$ are $(t+G_\sigma,\,b+G_\sigma/r',\,c_\sigma)$-late, where $c_\sigma$ is the last class before the copy of $L$ that belongs to $\sigma$. If $G_\sigma\ge z$, we do nothing and call $X_\sigma$ finished. If $G_\sigma<z$, we apply the macro-step to $X_\sigma$ with this copy of $L$. We remove the exceptions, choose one outcome $i$ for each remaining vertex, and let $X_{(\sigma,i)}$ be the set of the vertices with outcome $i$. Empty sets do no harm. The classes of a copy of $L$ that is not used are skipped, which is allowed since late vertices stay late if the class index increases.

Each macro-step adds at least $2h$ to $G_\sigma$. After $K$ steps the sum is at least $2hK\ge z$. So every vertex of $X$ that is never removed ends in exactly one set $X_\sigma$ with $G_\sigma\ge z$, where $\sigma$ has length at most $K$. Since $G_\sigma$ was below $z$ before the last step, $G_\sigma<z+4h$. The vertex is therefore $(t+z,\,b+(z+4h)/r',\,c+C')$-late, and $(z+4h)/r'\le z/r'+4h\le z/r'+d$. The number of removed vertices is at most $K(q+1)^{K-1}\cdot(q+1)\theta_0n=\theta n$.
\end{proof}

\begin{corollary}\label{cor:S}
$S(r)$ holds for every $r$ with $1\le r<3$.
\end{corollary}

\begin{proof}
Let $\varphi(r)=4r/(r+1)$, which is continuous and increasing. For $r<3$ we have $\varphi(r)-r=r(3-r)/(r+1)>0$. Let $\rho$ be the supremum of all $r\in[1,3)$ for which $S(r)$ holds. This set contains $1$ by Lemma~\ref{lem:S1}, and it contains with $r$ all smaller numbers that are at least $1$. If $\rho<3$, then $\varphi(\rho)>\rho\ge1$. By continuity there is an $r\le\rho$ such that $S(r)$ holds and $\varphi(r)>\rho$. By Lemma~\ref{lem:improve}, $S(r')$ holds for some $r'>\rho$ with $r'<3$, a contradiction. So $\rho=3$.
\end{proof}

The iterates of $\varphi$ can be written down. Since $\varphi(r)/(3-\varphi(r))=4r/(3-r)$, the $j$-th iterate of $1$ is $3\cdot4^j/(4^j+2)$, which is $2,\ 8/3,\ 32/11,\ 128/43,\dots$ for $j=1,2,3,4,\dots$.

\section{Proof of the lower bound}\label{sec:main}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We may assume $0<\eps<1$. We fix the data of the instances in the following order.
\begin{enumerate}
\item Let $r=3-\eps/2$. Choose a rational number $\bnd$ with $1/r<\bnd\le1/(3-\eps)$, and let $d=\bnd-1/r>0$.
\item By Corollary~\ref{cor:S}, $S(r)$ holds. Let $\ell_1,\dots,\ell_{C'}$ and $\alpha'$ be the data that it provides for $z=1$, this $d$ and $\theta=1/4$.
\item Let $C=C'+1$, $l_1=1/4$ and $l_{c+1}=\ell_c$ for $c=1,\dots,C'$. Since $\bnd>1/3$, we have $l_1\le\bnd$. Let $\alpha=\min\{1/4,\alpha'\}$.
\item Choose $g$ and $H$ as in Section~\ref{sec:construction}. Now the number $k$ of agents is fixed.
\item Let $M$ run through all positive integers for which all $Ml_c$ and $M\bnd$ are integers.
\end{enumerate}
There are infinitely many such $M$. Since $\alpha<1$, the set $V$ is not independent in class $1$, so this class has an edge, and its two directions are paths of agents. Hence $k\ge2$, and the largest distance in $G_M$ is at least $Ml_1=M/4$ unit edges, which tends to infinity. By Lemma~\ref{lem:unique} it is at most $M\bnd$.

Consider any schedule on $G_M$ and let $T$ be its makespan, divided by $M$. We claim that $T\ge(3-\eps)\bnd$. This is clear if $T>3\bnd$. Let $T\le3\bnd$. All vertices are $(0,0,0)$-late and hence $(0,0,1)$-late. We apply $S(r)$ with $c=1$, $t=b=0$ and $X=V$. All but at most $n/4$ vertices are $(1,\,1/r+d,\,C)$-late, and $1/r+d=\bnd$. The vertices that have no neighbour in class $1$ form an independent set of this class, so there are at most $n/4$ of them. So there is a vertex $v$ that is $(1,\bnd,C)$-late and has a neighbour $w$ in class $1$. Let $P$ be an increasing path that ends at $v$ with $|P|\le\bnd$ and $f(P)\ge1$. There is an agent whose path begins with $P$: if $P$ is not trivial, this is the agent with the path $P$, and if $P$ is trivial, it is the agent with the path $vw$ of length $l_1\le\bnd$. This agent is at $v$ for the first time at time $f(P)\ge1$ or later. Therefore
\[
T\ \ge\ 1\ \ge\ (3-\eps)\bnd .
\]
In unscaled units, every schedule has makespan at least $(3-\eps)M\bnd$, which is at least $(3-\eps)D$.
\end{proof}

Since the schedule of a set of agents contains a schedule for every subset, doubling agents does not decrease $\lambda$ and does not change $D$. So Theorem~\ref{thm:main} holds for every number of agents that is at least the number $k$ constructed here.

\begin{proof}[Proof of Proposition~\ref{prop:variants}]
(a) In $G_M$ all terminals and all vertices of degree at least $3$ are skeleton vertices. We show more, namely that the bound holds if all skeleton vertices can hold any number of agents. Lemma~\ref{lem:unique} concerns walks only, and the proof of Lemma~\ref{lem:cross} considers one agent and uses no exclusion. Lemma~\ref{lem:excl} includes this case, and the proof of Lemma~\ref{lem:edge} uses only the weaker property that opposite crossings have at most one common point. All other steps are built on these lemmas. So the proof of Theorem~\ref{thm:main} applies without change.

(b) Let $G_M$ be an instance from the proof of Theorem~\ref{thm:main} with $\eps/2$ in place of $\eps$, where $0<\eps<1$. For each skeleton vertex $v$ let $B_v$ be a rooted tree in which every vertex has at most two children. It has one leaf for each skeleton edge and each joining path at $v$, and one further leaf for each agent that starts at $v$ and for each agent whose target is $v$. (If only one leaf is needed, $B_v$ is a single vertex.) Replace $v$ by $B_v$. Attach each skeleton edge and each joining path to its leaf, and use the other leaves as the starts and targets of the agents. In the new graph $G_M'$ every vertex has degree at most $3$ and all terminals are distinct. The trees do not depend on $M$. Let $\beta$ be the largest number of edges of a tree $B_v$.

Contracting each $B_v$ to $v$ maps $G_M'$ to $G_M$ and maps every walk in $G_M'$ to a walk in $G_M$ that is not longer, where steps inside a tree become pauses. We transfer the lemmas with this map, again with lengths and times divided by $M$.
\begin{itemize}
\item \emph{Uniqueness.} Let $P$ be an increasing path from $u$ to $v$ and $e$ an edge of $P$. A walk in $G_M'$ from $B_u$ to $B_v$ that does not use all unit edges of $e$ is mapped to a walk from $u$ to $v$ with the same property. So it is longer than $3\bnd$.
\item \emph{Crossings.} Let $T\le3\bnd$. Let $a_i$ be the time of the first visit of an agent to $B_{v_i}$, and let $b_i$ be the last time before $a_i$ at which it is in some tree. The proof of Lemma~\ref{lem:cross}, applied to the image of its route, shows that at all times strictly between $b_i$ and $a_i$ the agent is strictly inside $e_i$, that it is in $B_{v_{i-1}}$ at time $b_i$, and that $b_i\ge a_{i-1}$. In $G_M'$ it is then at the two leaves to which $e_i$ is attached at the times $b_i$ and $a_i$. So it moves from one end of the path $e_i$ to the other during $[b_i,a_i]$.
\item \emph{Exclusion.} The proof of Lemma~\ref{lem:excl} concerns only two agents on the path $e$ including its ends, so it applies to $G_M'$.
\end{itemize}
Define $f(P)$ with the first visit to the tree of the last vertex of $P$. Section~\ref{sec:late} and the proof of Theorem~\ref{thm:main} use only the three properties above and remain valid. So every schedule on $G_M'$ has an unscaled makespan of at least $(3-\eps/2)M\bnd$.

An agent with the path $P$ has a route in $G_M'$ that follows $P$ and passes through at most $C+1$ trees. So its distance is at most $M\bnd+(C+1)\beta$. The distance of an agent whose path is an edge of class $1$ is at least $Ml_{\min}$, since it has to leave its first tree along an entire skeleton edge or joining path, and joining paths are longer than $Ml_{\min}$ because $l_{\min}\le l_1\le\bnd$. So the largest distance $D'$ tends to infinity. Finally,
\[
(3-\eps/2)M\bnd\ \ge\ (3-\eps)\big(M\bnd+(C+1)\beta\big)\ \ge\ (3-\eps)D'
\]
as soon as $\eps M\bnd/2\ge3(C+1)\beta$. This holds for all large $M$, because $C$, $\beta$ and $\bnd$ do not depend on $M$.
\end{proof}

\section{Consistently ordered shortest paths}\label{sec:classes}

\begin{proof}[Proof of Theorem~\ref{thm:classes}]
\emph{Upper bound.} We may assume that all $c$ classes are non-empty, since dropping empty classes only lowers the bound. Consider one class with $\rho$ agents. In this class every agent walks along its given shortest path $P_i$ without waiting. Let $\pos_i(u)$ be the distance from the start of $P_i$ to a vertex $u$ on $P_i$. If agent $i$ appears at time $x_i$, it is at $u$ at time $x_i+\pos_i(u)$ and at no other time.

Let $P_i$ and $P_j$ be two paths of the class and let $u,v$ be common vertices, with $u$ before $v$ on both. Both subpaths from $u$ to $v$ are shortest paths, so $\pos_i(v)-\pos_i(u)=\dist(u,v)=\pos_j(v)-\pos_j(u)$. Hence $\pos_j(u)-\pos_i(u)$ has the same value $\delta_{ij}$ for all common vertices $u$. The agents $i$ and $j$ are at the same vertex at the same time only if $x_i-x_j=\delta_{ij}$. If they used the same edge $uv$ in the same step in opposite directions, their paths would visit $u$ and $v$ in different orders, which is excluded. If they used it in the same direction, they would also be at the same vertex at the same time. So the only condition is $x_i-x_j\ne\delta_{ij}$ for each pair with common vertices.

Choose the times $x_i$ one after another. For the $m$-th agent at most $m-1$ values are forbidden, so one of the values $0,1,\dots,m-1$ is allowed. All agents of the class have arrived at time $D+\rho-1$ after the beginning of the class. At the next time they are absent, and the next class can begin. With class sizes $\rho_1,\dots,\rho_c$, the last class begins at time $\sum_{j<c}(D+\rho_j)$, and the last arrival is at or before the time
\[
\sum_{j=1}^c(D+\rho_j)-1=cD+k-1 .
\]

\emph{Path graphs.} In a path graph each agent has only one path between its terminals. The agents that go to the right form one class and the agents that go to the left another one. In each class common vertices are visited in the same order. So $\lambda\le2D+k-1$, and $\lambda\le D+k-1$ if all agents go in the same direction.

\emph{Tightness.} Let $D\ge1$ and $k\ge2$. Take the path with the vertices $0,1,\dots,D$. Let $\rho\ge1$ agents go from $0$ to $D$ and $k-\rho\ge1$ agents from $D$ to $0$. Consider any schedule, in unscaled time. For each agent let $a$ be its arrival time and $b$ the last time at which it is at its start. Between these times it is strictly inside the path. The proof of Lemma~\ref{lem:excl} with $M|e|=D$ shows that the intervals $[b,a]$ of two agents with opposite directions are disjoint. Order all agents by $b$. Agents with the same direction have different values of $b$, because at time $b$ both would be at the same vertex. Agents with opposite directions have different values because their intervals are disjoint. Divide this order into maximal blocks of consecutive agents with the same direction. Both directions occur, so the number $\beta$ of blocks is at least $2$.

Consider a block of $m$ agents and let $b^*$ be the smallest value of $b$ in it. The arrival times of its agents are $m$ different integers, because all agents of the block have the same target. Each of them is at least $b^*+D$. So the last arrival in the block is at time $b^*+D+m-1$ or later. The first agent of the next block has the opposite direction, and its interval begins after the beginning of all intervals of the block. As it is disjoint from them, it begins after all of them have ended, hence at least one step after the last arrival in the block. The first block begins at time $0$ or later. Summing over all blocks, with $m_1+\dots+m_\beta=k$, the makespan is at least
\[
\sum_{j=1}^{\beta}(D+m_j-1)+(\beta-1)=\beta D+k-1\ \ge\ 2D+k-1 .
\]
With the upper bound, $\lambda=2D+k-1$.
\end{proof}

For $D=1$ and $k=2$ the two agents exchange the ends of one edge and $\lambda=3$: the first agent moves from time $0$ to time $1$, the second appears at time $2$ at the vertex where the first one has vanished, and it arrives at time $3$. For $k\ge3$ the instances above use common starts and targets, which the model allows. The theorem does not say whether $2D+k-1$ is attained with pairwise distinct terminals.

\section{Room at terminals and branching vertices}\label{sec:relaxed}

\begin{proof}[Proof of Proposition~\ref{prop:relaxed}]
\emph{The bound $3D+2km$.} Every node of $U$ is a terminal or has degree at least $3$ in $G$, so it can hold any number of agents. The nodes divide each chosen path into at most $m$ \emph{segments}, since the ends of the path are nodes. An inner vertex of a segment is not a terminal and has degree $2$ in $U$. So if two chosen paths share an inner vertex or an edge of a segment, they share the entire segment, and they run through it in the same or in opposite directions. Different segments have no common inner vertices and no common edges.

Consider a segment of length $l$ with ends $u$ and $v$. Give it the period $2(l+k)$ and number the agents $0,1,\dots,k-1$. Agent $j$ may enter the segment at $u$ only at times congruent to $j$ and at $v$ only at times congruent to $l+k+j$ modulo $2(l+k)$. Inside the segment it does not wait. Agents that enter at $u$ are in the segment, ends included, at times whose residues lie in $[0,\,l+k-1]$. For agents that enter at $v$ the residues lie in $[l+k,\,2l+2k-1]$. These ranges are disjoint, so agents with opposite directions are never in the segment at the same time and use none of its edges in the same step. Two agents with the same direction that are in the segment at the same time entered it in the same period at different times, so they are always at different vertices and use different edges in each step. So there are no conflicts.

All agents appear at time $0$. At each segment an agent waits at most $2(l+k)-1$ steps and then needs $l$ steps, which is at most $3l+2k$ together. Summing over the at most $m$ segments of its path, which have total length at most $D$, gives an arrival time of at most $3D+2km$.

\emph{Choice of the paths.} Number the edges of $G$ as $e_1,e_2,\dots$ and give $e_j$ the weight $1+2^{-j-1}$. The total perturbation is less than $1$ and lengths are integers, so every path of minimum weight is a shortest path. Different sets of edges have different perturbations. So for each pair of vertices there is exactly one path of minimum weight, and we choose these paths for the agents. Each subpath of a chosen path is the path of minimum weight between its ends. Therefore, if two chosen paths $P_i$ and $P_j$ have two common vertices, they share the entire part between them, and $P_i\cap P_j$ is empty or a common subpath of both, possibly a single vertex.

We count the nodes on $P_i$. Two of them are the ends of $P_i$. Let $x$ be another one. If $x$ is an end of some $P_j$, then $x$ is also an end of the subpath $P_i\cap P_j$. If $x$ is not a terminal, it has degree at least $3$ in $U$, so some $P_j$ contains an edge at $x$ that does not belong to $P_i$. Then $x$ is an end of $P_i\cap P_j$, since both edges of $P_j$ at $x$ would belong to $P_i$ if $x$ were an inner vertex of this subpath. Each of the other $k-1$ paths contributes at most two such ends. So $P_i$ contains at most $2+2(k-1)=2k$ nodes, and $m=2k-1$ is possible.
\end{proof}

By Proposition~\ref{prop:variants}(a), for every $c<3$ and every function $g$ the bound $\lambda\le cD+g(k)$ fails in the relaxed model. By Proposition~\ref{prop:relaxed} it holds there for $c=3$ and $g(k)=2k(2k-1)$. So $3$ is the smallest possible constant in the relaxed model.

\section{Numerical checks}\label{sec:numerics}

The following computations use exact integer arithmetic.

\paragraph{Lemma~\ref{lem:edge}.}
For one road with one agent in each of the sets $A_0,\dots,A_q,B_0,\dots,B_q$, crossings of duration exactly $h$ and $t=0$, all admissible integer starting times below a bound $W$ were enumerated for $(h,q,W)=(1,1,7),\ (2,1,9),\ (2,2,9),\ (4,2,14)$. These are $256$, $302$, $2652$ and $13298$ cases. The inequality of Lemma~\ref{lem:edge} holds in all of them.

\paragraph{Theorem~\ref{thm:classes}.}
The optimal makespan in the model of Section~\ref{sec:model} was computed by breadth-first search for all $855$ multisets of $k$ agents on path graphs with $3$, $4$ or $5$ vertices and $k=2$, with $3$ or $4$ vertices and $k=3$, and with $3$ vertices and $k=4$. In all cases it is at most $2D+k-1$, and at most $D+k-1$ if all agents go in the same direction. For end-to-end instances with $(D;\rho,k-\rho)=(2;1,1),\ (3;1,2),\ (2;2,2),\ (4;1,2)$ it equals $2D+k-1$.

The checks cover small cases only. They do not include an instance of Theorem~\ref{thm:main}, whose graphs are far too large for such a computation.

\section{Limits and open questions}\label{sec:limits}

\begin{itemize}
\item It is open to us whether $\lambda\le cD+g(k)$ holds for all graphs with some constant $c$ and some function $g$. Corollary~\ref{cor:nobound} shows that $c\ge3$ would be necessary. Proposition~\ref{prop:relaxed} gives $c=3$ if there is room at terminals and branching vertices.
\item The number $k$ in Theorem~\ref{thm:main} is fixed for each $\eps$, but very large, and we did not try to reduce it. The smallest $k$ for which $\lambda>2D+k$ occurs is not determined, and we do not know a small explicit example.
\item The graphs in Theorem~\ref{thm:main} contain cycles, all of them long. Theorem~\ref{thm:classes} covers path graphs. The best constant for general trees remains open here.
\item The value $4r/(r+1)$ in Lemma~\ref{lem:improve} is what the argument guarantees on one road. We do not claim that it is the best possible value for a single improvement step. Only the limit $3$ matters for Theorem~\ref{thm:main}.
\end{itemize}

\section*{Use of AI}

The author chose the problems and is responsible for the content.

\end{document}